\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Minimum Ramsey numbers for graphs with a prescribed number of edges and Erd\H{o}s Problem 1182},
  pdfauthor={Qiyuan Gu}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Fil}{\mathcal F}
\newcommand{\calO}{\mathcal O}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}

\title{Minimum Ramsey numbers for graphs with a prescribed\\
number of edges and Erd\H{o}s Problem 1182}
\author{Qiyuan Gu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that every graph \(G\) with \(m\) edges satisfies
\(R(K_3,G)\ge c\,m^{2/3}/(\log m)^{1/3}\) for an absolute constant
\(c>0\) and all sufficiently large \(m\).
This proves a conjecture of Sudakov from 2007 and, together with his
upper bound, determines the minimum of \(R(K_3,G)\) over all graphs
with \(m\) edges up to an absolute constant factor.
As an application, the maximum number of edges of a connected graph
\(G\) on \(n\) vertices with \(R(K_3,G)=2n-1\) is
\(\Theta(n^{3/2}\sqrt{\log n})\).
This determines the order of magnitude of the last unresolved quantity
in Erd\H{o}s Problem~1182.
The proof uses the triangle-free process: for a fixed copy of a graph
in \(K_N\), a martingale inequality of Freedman bounds the probability
that the first steps of the process select none of its edges.
The deduction of the lower bound from the estimates of Bennett and
Bohman for the triangle-free process is formalized in Lean~4.
\end{abstract}

\section{Introduction}

For graphs \(A\) and \(B\), the Ramsey number \(R(A,B)\) is the least
integer \(N\) such that every red--blue coloring of the edges of \(K_N\)
contains a red copy of \(A\) or a blue copy of \(B\).
In 1980 Harary asked how \(R(A,B)\) depends on the numbers of edges
of \(A\) and \(B\); see~\cite{EFRS87}.
When \(A\) is a triangle, the largest value of \(R(K_3,G)\) over
graphs \(G\) with \(m\) edges and no isolated vertices is \(2m+1\):
this was conjectured by Harary and proved by
Sidorenko~\cite{Sidorenko93}, and equality holds for trees.
We study the smallest value,
\[
\rho(m)=\min\{R(K_3,G):e(G)=m\},
\]
where the minimum is over all finite simple graphs with exactly
\(m\) edges.

Erd\H{o}s, Faudree, Rousseau and Schelp~\cite[Corollary~3]{EFRS87}
proved
\[
m^{3/5}\ll\rho(m)\ll m^{2/3},
\]
and Erd\H{o}s~\cite[p.~56]{Erdos81} suspected that the upper bound is
close to the truth.
Sudakov~\cite[Theorem~1.1]{Sudakov07} confirmed this by proving
\begin{equation}\label{eq:sudakov}
\frac{m^{2/3}}{(\log m)^{2/3}}
\ll\rho(m)\ll
\frac{m^{2/3}}{(\log m)^{1/3}}.
\end{equation}
The upper bound is given by a disjoint union of cliques, together
with the bound \(R(K_3,K_k)=O(k^2/\log k)\) of Ajtai, Koml\'os and
Szemer\'edi~\cite{AKS80}.
The lower bound comes from a random graph from which a maximal family
of edge-disjoint triangles is removed.
Sudakov conjectured that the upper bound in~\eqref{eq:sudakov} gives
the correct order, that is, that
\(R(K_3,G)\ge c\,m^{2/3}/(\log m)^{1/3}\) for every graph \(G\) with
\(m\) edges, and suggested the semi-random method of
Kim~\cite{Kim95} as a possible approach;
see~\cite[Section~3]{Sudakov07}.
We prove this conjecture.

\begin{theorem}\label{thm:main}
There is an absolute constant \(c>0\) such that, for every sufficiently
large integer \(m\) and every graph \(G\) with \(m\) edges,
\[
R(K_3,G)\ge c\,\frac{m^{2/3}}{(\log m)^{1/3}}.
\]
Consequently,
\[
\rho(m)=\Theta\!\left(\frac{m^{2/3}}{(\log m)^{1/3}}\right).
\]
\end{theorem}

The triangle-free graphs in the proof are produced by the
triangle-free process, which Bohman~\cite{Bohman09} used to give a
second proof of Kim's theorem \(R(K_3,K_k)=\Omega(k^2/\log k)\);
see also~\cite{BK21,FGM20}.
The lower bound in Theorem~\ref{thm:main} follows from the next
proposition.

\begin{proposition}\label{prop:main}
There is an absolute constant \(A\ge1\) such that the following holds
for all sufficiently large \(N\).
If \(H\) is a graph on \(k\) vertices, where \(2\le k\le N\), and
\begin{equation}\label{eq:H}
\Delta(H)\le N^{9/10},
\qquad e(H)\ge A k\sqrt{N\log N},
\end{equation}
then there is a triangle-free graph \(J\) on \(N\) vertices
whose complement contains no copy of \(H\).
\end{proposition}

For \(H=K_k\) with \(k=\lceil2A\sqrt{N\log N}\,\rceil+1\), the
conclusion is \(R(K_3,K_k)>N\), which is Kim's theorem.
Proposition~\ref{prop:main} shows that the complete graph may be
replaced by any graph on at most \(N\) vertices with average degree at
least \(2A\sqrt{N\log N}\) and maximum degree at most \(N^{9/10}\).

To prove Proposition~\ref{prop:main} we run the triangle-free process
on \(N\) vertices for \(I\) steps, where \(I\) is a small constant
multiple of \(N^{3/2}\sqrt{\log N}\); see~\eqref{eq:I}.
During these steps the number of open pairs is controlled by the
estimates of Bennett and Bohman~\cite{BB} for the random greedy
independent set algorithm, and the analysis of the process up to its
end~\cite{BK21,FGM20} is not needed.
Consider a fixed copy of \(H\) in \(K_N\), with \(m=e(H)\) edges.
We show that, at every step, the number of its pairs that are still
open is at least a constant multiple of the expected number, except on
an event of probability
\[
\exp\!\left(-\Omega\!\left(m\sqrt{\frac{\log N}{N}}\right)\right).
\]
This is deduced from Freedman's martingale
inequality~\cite{Freedman75}; the conditional variances are bounded
through the trace of a product of adjacency matrices, and this is
where the bound on \(\Delta(H)\) is used.
It follows that the process selects an edge of the copy within \(I\)
steps, except on an event whose probability has the same form.
Since there are at most \(N^k\) copies of \(H\) in \(K_N\), a union
bound gives the proposition when \(m\ge Ak\sqrt{N\log N}\).

Section~\ref{sec:reduction} deduces Theorem~\ref{thm:main} from
Proposition~\ref{prop:main}, by passing to a subgraph of maximum degree
at most \(N^{9/10}\).
Section~\ref{sec:process} contains the estimates for the triangle-free
process, and Section~\ref{sec:proof} the proof of
Proposition~\ref{prop:main}.
Section~\ref{sec:good} gives the application to
Erd\H{o}s Problem~1182: the maximum number of edges of a
\(K_3\)-good graph on \(n\) vertices is
\(\Theta(n^{3/2}\sqrt{\log n})\) (Corollary~\ref{cor:good}).

All graphs are finite and simple, and subgraphs need not be induced.
We write \(v(G)\), \(e(G)\) and \(\Delta(G)\) for the number of
vertices, the number of edges and the maximum degree of a graph \(G\).
All logarithms are natural.
We write \(a\ll b\) if \(a\le Cb\) for an absolute constant \(C\) and
all sufficiently large values of the parameter.
Implicit constants are absolute unless indicated otherwise.
The estimates in Sections~\ref{sec:process} and~\ref{sec:proof} are
uniform over the graphs \(H\) satisfying~\eqref{eq:H}.

\section{Reduction to graphs of bounded maximum degree}\label{sec:reduction}

\begin{lemma}\label{lem:subgraph}
For each fixed \(C>0\) and all sufficiently large \(N\), every graph
\(G\) with \(v(G)\le N\) and
\[
e(G)\ge C N^{3/2}\sqrt{\log N}
\]
contains a nonempty subgraph \(H\) such that
\[
\Delta(H)\le N^{9/10},
\qquad \frac{e(H)}{v(H)}\ge\frac C6\sqrt{N\log N}.
\]
\end{lemma}

\begin{proof}
Write \(n=v(G)\). Retain any
\(m_0=\lceil C N^{3/2}\sqrt{\log N}\rceil\) edges of \(G\),
obtaining a spanning subgraph \(G_0\).
Let
\[
U=\{x\in V(G_0):d_{G_0}(x)>N^{9/10}\},
\qquad h=|U|,
\qquad V_0=V(G_0)\setminus U.
\]
The degree sum gives
\begin{equation}\label{eq:U}
h\le\frac{2m_0}{N^{9/10}}
=O_C\bigl(N^{3/5}\sqrt{\log N}\bigr).
\end{equation}
Also, \(m_0\le\binom n2<n^2/2\), so \(n>\sqrt{2m_0}\).
It follows that
\[
\frac hn\le\frac{\sqrt{2m_0}}{N^{9/10}}
=O_C\!\left(N^{-3/20}(\log N)^{1/4}\right)=o(1).
\]
Thus \(h<N^{9/10}\) and \(|V_0|\ge h\) for all sufficiently large
\(N\), uniformly in \(n\le N\).

At least one of the three sets of edges within \(U\), within \(V_0\),
and between \(U\) and \(V_0\) has size at least \(m_0/3\).
If \(e(G_0[V_0])\ge m_0/3\), take \(H=G_0[V_0]\).
If \(e(G_0[U])\ge m_0/3\), take \(H=G_0[U]\).
In either case the maximum degree is at most \(N^{9/10}\), and
\[
\frac{e(H)}{v(H)}\ge\frac{m_0}{3n}
\ge\frac C3\sqrt{N\log N}.
\]

It remains to consider the case \(e_{G_0}(U,V_0)\ge m_0/3\), in which
\(h>0\).
Averaging over the \(h\)-element subsets \(S\) of \(V_0\) gives one with
\[
e_{G_0}(U,S)\ge\frac{h}{|V_0|}\,e_{G_0}(U,V_0)
\ge\frac{m_0h}{3n}.
\]
Let \(H\) be the bipartite graph formed by these edges between \(U\)
and \(S\).
Then \(v(H)=2h\), \(\Delta(H)\le h<N^{9/10}\), and
\[
\frac{e(H)}{v(H)}\ge\frac{m_0}{6n}
\ge\frac C6\sqrt{N\log N}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, assuming
Proposition~\ref{prop:main}]
Let \(A\ge1\) be the constant in the proposition, and set
\[
c=(12A)^{-2/3},\qquad
N=\left\lfloor c\,\frac{m^{2/3}}{(\log m)^{1/3}}\right\rfloor.
\]
For sufficiently large \(m\), we have \(N\le m\), and hence
\[
6A N^{3/2}\sqrt{\log N}
\le6A c^{3/2}m\sqrt{\frac{\log N}{\log m}}
\le\frac m2.
\]
In particular,
\(\lceil6A N^{3/2}\sqrt{\log N}\rceil\le m\).

Let \(G\) be any graph with \(m\) edges.
If \(v(G)>N\), then \(R(K_3,G)\ge v(G)>N\).
Otherwise, Lemma~\ref{lem:subgraph} with \(C=6A\) supplies a
subgraph \(H\subseteq G\) satisfying~\eqref{eq:H} with \(k=v(H)\).
Proposition~\ref{prop:main} gives a triangle-free graph \(J\) on
\(N\) vertices whose complement contains no copy of \(H\), and
therefore no copy of \(G\). Coloring the edges of \(J\) red and the
remaining pairs blue yields \(R(K_3,G)>N\).
Since the Ramsey number is an integer, in both cases
\[
R(K_3,G)\ge N+1>
 c\,\frac{m^{2/3}}{(\log m)^{1/3}}.
\]

The matching upper bound is the case \(s=3\) of the second assertion
of~\cite[Theorem~1.1]{Sudakov07}.
\end{proof}

\section{Estimates for the triangle-free process}\label{sec:process}

Fix \(N\), and write
\[
M=\binom N2,\qquad D=N-2.
\]
The triangle-free process~\cite{Bohman09} starts with the empty graph
\(J_0\) on \([N]=\{1,\ldots,N\}\).
A pair of vertices is \emph{open} in \(J_i\) if it is not an edge of
\(J_i\) and adding it to \(J_i\) would not create a triangle.
Write \(\calO_i\) for the set of open pairs in \(J_i\) and
\(Q_i=|\calO_i|\).
The graph \(J_{i+1}\) is obtained from \(J_i\) by adding a pair chosen
uniformly at random from \(\calO_i\); if \(\calO_i\) is empty, then
\(J_{i+1}=J_i\).
Every \(J_i\) is triangle-free.
Let \(\Fil_i\) be the \(\sigma\)-algebra generated by the first \(i\)
steps.

For \(e\in\calO_i\), let \(Y_i(e)\) be the number of pairs
\(f\in\calO_i\setminus\{e\}\) that are no longer open once \(e\) has
been added to \(J_i\).
These are the pairs \(f\in\calO_i\) that form a triangle together
with \(e\) and an edge of \(J_i\).
In particular, \(f\) is counted by \(Y_i(e)\) if and only if \(e\) is
counted by \(Y_i(f)\).
Set
\[
t_i=\frac{i\sqrt D}{M},
\qquad q_i=\exp(-t_i^2).
\]

\begin{lemma}\label{lem:process}
There are absolute constants \(b,\epsilon,\tau>0\) with
\begin{equation}\label{eq:constants}
\epsilon<\min\{b/10,1/1000\},
\qquad \tau^2<\epsilon,
\qquad \tau\le1,
\end{equation}
such that, for
\begin{equation}\label{eq:I}
I=\left\lfloor \tau\frac{M}{\sqrt D}\sqrt{\log N}\right\rfloor,
\end{equation}
the following estimates hold with probability \(1-o(1)\),
simultaneously for \(0\le i\le I\) and \(e\in\calO_i\):
\begin{align}
\left|\frac{Q_i}{Mq_i}-1\right|&\le N^{-b},
&
\left|Y_i(e)-2t_iq_i\sqrt D\right|&\le N^{1/2-b},
\label{eq:QY}\\
\Delta(J_i)&\le L:=N^{1/2+2\epsilon},
&
\kappa(J_i)&\le K:=N^{3\epsilon}.
\label{eq:degrees}
\end{align}
Here
\[
\kappa(J)=\max_{x\ne y}|N_J(x)\cap N_J(y)|
\]
is the maximum number of common neighbors of two vertices of \(J\).
\end{lemma}

\begin{proof}
The estimates~\eqref{eq:QY} are a special case of the estimates of
Bennett and Bohman~\cite[Section~4]{BB} for the random greedy
independent set algorithm.
Consider the \(3\)-uniform hypergraph whose vertices are the \(M\)
edges of \(K_N\) and whose edges are the triangles of \(K_N\).
It is \(D\)-regular, two of its vertices lie in at most one common
edge, and two distinct edges share at most one vertex, so that the
\(2\)-codegree \(\Gamma\) of~\cite{BB} is zero.
For large \(N\), the hypotheses of~\cite[Theorem~1.1]{BB} therefore
hold for uniformity \(3\), with the parameter \(\epsilon\) of that
theorem equal to \(1/10\):
\[
D>M^{1/10},\qquad 1<D^{2/5},\qquad \Gamma=0<D^{9/10}.
\]
The random greedy independent set algorithm in this hypergraph is
the triangle-free process.
The notation corresponds as follows:
\[
\begin{array}{c@{\qquad}l}
\text{Bennett and Bohman~\cite{BB}} & \text{Here}\\[3pt]
\hline
N & M=\binom N2\\[3pt]
(D,r) & (N-2,3)\\[3pt]
(V(i),d_2(i,e)) & (\calO_i,Y_i(e))\\[3pt]
(t,q(t)) & (t_i,q_i)=(i\sqrt D/M,e^{-t_i^2})\\[3pt]
i_{\max} & \zeta M D^{-1/2}\sqrt{\log M}
\end{array}
\]
Here \(\zeta>0\) is the constant of~\cite[Section~4]{BB}, and the
expected trajectory of \(d_2\) is \(2t_iq_i\sqrt D\).
By~\cite[Section~4]{BB}, with probability \(1-o(1)\), the
estimates (8) and (9) of~\cite{BB} hold for all \(i<i_{\max}\).
The estimate (8), and the difference of the two estimates in (9) for
edges of size two, state that
\[
|Q_i-Mq_i|\le MD^{-\delta}f_v(t_i)
\quad\text{and}\quad
\bigl|Y_i(e)-2t_iq_i\sqrt D\bigr|\le2D^{1/2-\delta}f_2(t_i)
\]
for some fixed \(\delta>0\).
For uniformity \(3\), the functions \(f_v\) and \(f_2\) are
\cite[p.~18]{BB}
\[
f_v(t)=(1+t^2)e^{\alpha t+\beta t^2}q(t)^2,
\qquad
f_2(t)=(1+t^3)e^{\alpha t+\beta t^2}q(t)^2,
\]
where \(q(t)=e^{-t^2}\) and \(\alpha,\beta>0\) are fixed constants.
For \(t\le\tau\sqrt{\log N}\) we have
\((1+t^2+t^3)e^{\alpha t}=N^{o(1)}\),
\(e^{\beta t^2}\le N^{\beta\tau^2}\) and \(q(t)\le1\).
Hence, for \(i\le I\), the relative error for \(Q_i\) is at most
\(N^{-\delta+\beta\tau^2+o(1)}\), and the error for \(Y_i(e)\) is at
most \(N^{1/2-\delta+\beta\tau^2+o(1)}\).
Choose \(b=\delta/2\), then choose \(\epsilon\) as
in~\eqref{eq:constants}, and finally choose \(\tau>0\) so small that
\eqref{eq:constants} holds, \(\beta\tau^2<\delta/4\), and
\(\tau<\zeta\).
Then \(I<i_{\max}\), since \(M\ge N\) for large \(N\), and
\eqref{eq:QY} holds for large \(N\).
Since \(t_i\le\tau\sqrt{\log N}\) for \(i\le I\) and
\(\tau^2<\epsilon\), we also have
\begin{equation}\label{eq:q-lower}
q_i\ge N^{-\epsilon}\qquad (0\le i\le I).
\end{equation}

It remains to prove~\eqref{eq:degrees}.
Let \(\mathcal E\) be the event that~\eqref{eq:QY} holds for all
\(0\le i\le I\) and all \(e\in\calO_i\).
If~\eqref{eq:QY} holds at step \(i\le I\), then,
by~\eqref{eq:q-lower},
\[
Q_i\ge \tfrac12 MN^{-\epsilon},
\]
so each open pair is selected at step \(i+1\) with probability at
most \(2N^\epsilon/M\).
Consequently, for every fixed set \(S\) of pairs,
\begin{equation}\label{eq:fixed-pairs}
\Prob\bigl(\mathcal E\text{ holds and }S\subseteq E(J_I)\bigr)
\le\left(\frac{2IN^\epsilon}{M}\right)^{|S|}
\le \left(C N^{-1/2+\epsilon}\sqrt{\log N}\right)^{|S|}
=:p_*^{|S|}.
\end{equation}
Indeed, there are at most \(I^{|S|}\) ways to assign distinct steps to
the pairs of \(S\).
For each assignment, conditioning successively on the
\(\sigma\)-algebras \(\Fil_i\) shows that the probability that every
pair of \(S\) is selected at its assigned step, from a state in
which~\eqref{eq:QY} holds, is at most \((2N^\epsilon/M)^{|S|}\).

If \(\Delta(J_I)>L\), then \(J_I\) contains a star with
\(\lceil L\rceil\) edges.
Since
\[
Np_*=O\bigl(N^{1/2+\epsilon}\sqrt{\log N}\bigr),
\]
a union bound over the centers and the sets of leaves of such stars
gives, by~\eqref{eq:fixed-pairs},
\[
\Prob\bigl(\mathcal E\text{ holds and }\Delta(J_I)>L\bigr)
\le N\binom{N}{\lceil L\rceil}p_*^{\lceil L\rceil}
\le N\exp\bigl(-\tfrac12\epsilon L\log N\bigr)
\]
for large \(N\).
Similarly, if \(\kappa(J_I)>K\), then \(J_I\) contains the
\(2\lceil K\rceil\) edges joining some two vertices to
\(\lceil K\rceil\) common neighbors, so
\[
\Prob\bigl(\mathcal E\text{ holds and }\kappa(J_I)>K\bigr)
\le N^2\binom{N}{\lceil K\rceil}p_*^{2\lceil K\rceil}
\le N^2\exp\bigl(-\tfrac12\epsilon K\log N\bigr),
\]
using \(Np_*^2=O(N^{2\epsilon}\log N)\).
Both bounds are \(o(1)\).
Since \(J_i\subseteq J_I\) for \(i\le I\), the probability that
\(\mathcal E\) holds and~\eqref{eq:degrees} fails for some \(i\le I\)
is \(o(1)\).
As \(\Prob(\mathcal E)=1-o(1)\), the lemma follows.
\end{proof}

Fix the constants in Lemma~\ref{lem:process} from now on.
Let \(T\) be the least \(i<I\) such that~\eqref{eq:QY}
or~\eqref{eq:degrees} fails at step \(i\), and let \(T=I\) if there is
no such \(i\).
Then \(T\) is a stopping time,
\begin{equation}\label{eq:T}
\Prob(T<I)=o(1),
\end{equation}
and the estimates~\eqref{eq:QY} and~\eqref{eq:degrees} hold at every
step \(i<T\).
The stopping time \(T\) does not depend on \(H\).

\section{Proof of Proposition~\ref{prop:main}}\label{sec:proof}

The following lemma is Freedman's
inequality~\cite[Theorem~(1.6)]{Freedman75} for martingales whose
increments are bounded from above.
Freedman states it for increments bounded by \(1\) in absolute value,
with the bound \(e^a\bigl(v/(a+v)\bigr)^{a+v}\), which
is~\eqref{eq:freedman} for \(B=1\).
We include the short proof.

\begin{lemma}\label{lem:freedman}
Let \((Z_j)_{j=0}^s\) be a martingale with respect to a filtration
\((\Fil_j)_{j=0}^s\), with \(Z_0=0\).
Suppose that \(Z_{j+1}-Z_j\le B\) almost surely and
\[
\sum_{j=0}^{s-1}
\E\bigl[(Z_{j+1}-Z_j)^2\mid\Fil_j\bigr]\le v
\]
almost surely, where \(B,v>0\) are deterministic.
Then, for every \(a>0\),
\begin{equation}\label{eq:freedman}
\Prob\left(\max_{0\le j\le s}Z_j\ge a\right)
\le \exp\left[-\frac{v}{B^2}
h\left(\frac{aB}{v}\right)\right],
\qquad h(u)=(1+u)\log(1+u)-u.
\end{equation}
\end{lemma}

\begin{proof}
For \(x\le B\) and \(\theta>0\), the integral form of the remainder in
Taylor's formula gives
\[
e^{\theta x}-1-\theta x
=x^2\int_0^\theta(\theta-r)e^{rx}\,dr
\le \frac{x^2}{B^2}(e^{\theta B}-1-\theta B).
\]
Write
\[
V_j=\sum_{i<j}\E\bigl[(Z_{i+1}-Z_i)^2\mid\Fil_i\bigr],
\qquad
\psi(\theta)=\frac{e^{\theta B}-1-\theta B}{B^2}.
\]
Taking conditional expectations shows that
\(\exp(\theta Z_j-\psi(\theta)V_j)\) is a nonnegative
supermartingale starting at \(1\).
Stop it at the first \(j\) with \(Z_j\ge a\), or at \(s\) if there is
no such \(j\).
Since \(V_j\le v\), the probability that \(Z_j\ge a\) for some \(j\)
is at most \(\exp(-\theta a+\psi(\theta)v)\).
Taking \(\theta=B^{-1}\log(1+aB/v)\) gives~\eqref{eq:freedman}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:main}]
Let \(H\) satisfy~\eqref{eq:H}.
Fix an injective map from \(V(H)\) to \([N]\), let \(W\) be the image
of \(E(H)\), and write
\[
m=|W|=e(H),\qquad X_i=|W\cap\calO_i|.
\]
Thus \(X_0=m\).
Let \(\ell_i=X_i-X_{i+1}\) be the number of pairs of \(W\) that are
open in \(J_i\) but not in \(J_{i+1}\).
Write \(\E_i\) and \(\Var_i\) for expectation and variance conditional
on \(\Fil_i\).
For \(i<T\),
\begin{equation}\label{eq:drift}
\E_i\ell_i=\frac1{Q_i}\sum_{e\in W\cap\calO_i}(1+Y_i(e)).
\end{equation}
Indeed, a pair \(e\in\calO_i\) is not open in \(J_{i+1}\) exactly when
the pair selected at step \(i+1\) is \(e\) itself or one of the
\(Y_i(e)\) pairs \(f\) such that \(e\) is counted by \(Y_i(f)\).

\paragraph{The martingale.}
Define deterministic quantities
\begin{equation}\label{eq:a-g}
a_i=\frac{1+2t_iq_i\sqrt D+N^{1/2-b}}
           {Mq_i(1-N^{-b})},
\qquad
g_0=1,\qquad g_{i+1}=g_i(1-a_i)
\end{equation}
for \(0\le i<I\).
For large \(N\), \(0<a_i<1/2\), and~\eqref{eq:QY}
and~\eqref{eq:drift} imply \(\E_i\ell_i\le a_iX_i\) for \(i<T\).
We also have, uniformly for \(0\le j\le I\),
\begin{equation}\label{eq:g-q}
\frac{g_j}{q_j}=1+o(1),
\qquad \frac12q_j\le g_j\le2q_j.
\end{equation}
To see this, put \(\Delta t=\sqrt D/M\).
The main term in \(a_i\) is \(2t_i\Delta t\), whose sum over
\(i<j\) is \(t_j^2+O(I(\Delta t)^2)\).
The factor \((1-N^{-b})^{-1}\) in~\eqref{eq:a-g} changes this sum by
\(O(N^{-b}\log N)\), and the remaining terms contribute at most
\[
O\left(
N^{-1/2+\epsilon}\sqrt{\log N}
+N^{-b+\epsilon}\sqrt{\log N}
\right)=o(1),
\]
by~\eqref{eq:q-lower}.
Thus \(\sum_{i<j}a_i=t_j^2+o(1)\) uniformly in \(j\).
Moreover,
\[
\max_{i<I}a_i=O(N^{-3/2}\sqrt{\log N}),
\]
so \(\sum_{i<I}a_i^2=o(1)\).
Taking logarithms of the product defining \(g_j\)
proves~\eqref{eq:g-q}.

Let \(Z_0=0\), and define a martingale \((Z_i)_{i=0}^I\) by
\begin{equation}\label{eq:Z}
Z_{i+1}-Z_i=
\begin{cases}
(\ell_i-\E_i\ell_i)/g_{i+1},&i<T,\\
0,&i\ge T.
\end{cases}
\end{equation}
For \(j\le T\), summing the identity
\(X_{i+1}/g_{i+1}-X_i/g_i=(a_iX_i-\ell_i)/g_{i+1}\) over \(i<j\)
gives
\begin{equation}\label{eq:X-Z}
\frac{X_j}{g_j}
=m-Z_j+\sum_{i<j}\frac{a_iX_i-\E_i\ell_i}{g_{i+1}}
\ge m-Z_j.
\end{equation}

Let \(i<T\).
If the pair \(e\) is selected at step \(i+1\), then
\[
\ell_i\le 1+Y_i(e)
\le 1+2t_iq_i\sqrt D+N^{1/2-b}.
\]
Since \(\E_i\ell_i\ge0\), \(t_i\le\sqrt{\log N}\),
\(q_{i+1}/q_i=1-o(1)\) and \(b>10\epsilon\), it follows
from~\eqref{eq:g-q} and~\eqref{eq:q-lower} that
\begin{equation}\label{eq:increment}
Z_{i+1}-Z_i\le B:=10\sqrt{N\log N}
\end{equation}
for all sufficiently large \(N\).
For \(i\ge T\) the increment is zero.

\paragraph{Conditional variances.}
Let \(A_H\) be the \(N\times N\) adjacency matrix of the graph with
edge set \(W\), and let \(R_i\) be the adjacency matrix of \(J_i\).
If the pair \(xy\) is selected at step \(i+1\), then the number of
pairs of \(W\) other than \(xy\) that are open in \(J_i\) but not in
\(J_{i+1}\) is at most
\[
(A_HR_i)_{xy}+(A_HR_i)_{yx},
\]
and the pair \(xy\) itself contributes at most \(\ind_{\{xy\in W\}}\)
to \(\ell_i\).
Writing \(\ell_i(xy)\) for the value of \(\ell_i\) when \(xy\) is
selected and using \((u+v)^2\le2u^2+2v^2\) twice, we obtain
\begin{equation}\label{eq:loss}
\sum_{xy\in\calO_i}\ell_i(xy)^2
\le 2m+4\|A_HR_i\|_F^2,
\end{equation}
where \(\|\cdot\|_F\) is the Frobenius norm.
The sum here is over unordered pairs; the two matrix entries
account for the two orderings of each pair.

For \(i<T\), since \(A_H\) and \(R_i\) are symmetric,
\begin{align}
\|A_HR_i\|_F^2
&=\tr(A_H^2R_i^2)\notag\\
&\le 2m\bigl(\Delta(J_i)+K\Delta(H)\bigr).
\label{eq:trace}
\end{align}
Indeed, the diagonal entries of \(A_H^2\) and \(R_i^2\) are the
degrees, so the diagonal terms contribute at most
\(\Delta(J_i)\sum_x d_H(x)=2m\Delta(J_i)\).
For \(x\ne y\), the entry \((R_i^2)_{xy}\) is at most \(K\)
by~\eqref{eq:degrees},
whereas all entries of \(A_H^2\) are nonnegative and
\[
\sum_{x,y}(A_H^2)_{xy}
=\sum_x d_H(x)^2\le2m\Delta(H).
\]

Since the pair selected at step \(i+1\) is uniformly distributed
on \(\calO_i\), the bounds
\eqref{eq:loss} and~\eqref{eq:trace} give, for \(i<T\),
\[
\Var_i(Z_{i+1}-Z_i)
\le \frac{C_1m(1+L+K\Delta(H))}{Q_i g_{i+1}^2}.
\]
The conditional variance is zero for \(i\ge T\).
Summing over the at most \(I\) steps and using
\eqref{eq:I}, \eqref{eq:QY}, \eqref{eq:degrees},
\eqref{eq:q-lower} and~\eqref{eq:g-q}, we obtain the deterministic
bound
\begin{equation}\label{eq:variance}
\sum_{i<I}\Var_i(Z_{i+1}-Z_i)
\le C_2m\sqrt{\log N}
\left(N^{5\epsilon}+\Delta(H)N^{-1/2+6\epsilon}\right).
\end{equation}
Since \(\Delta(H)\le N^{9/10}\) and \(\epsilon<1/1000\),
the right side is at most
\begin{equation}\label{eq:v}
v:=mB N^{-1/20}
\end{equation}
for large \(N\).

\paragraph{The number of open pairs of \(W\).}
Apply Lemma~\ref{lem:freedman} with \(s=I\), \(a=m/2\), and
\(v\) as in~\eqref{eq:v}.
Since
\[
\frac{aB}{v}=\frac{N^{1/20}}2,
\qquad
h\!\left(\frac{N^{1/20}}2\right)\gg N^{1/20}\log N,
\]
the lemma and~\eqref{eq:X-Z} give, for an absolute constant
\(c_1>0\),
\begin{equation}\label{eq:deviation}
\Prob\left(\exists j\le T:\frac{X_j}{g_j}<\frac m2\right)
\le \exp\left(-c_1m\sqrt{\frac{\log N}{N}}\right).
\end{equation}
The weaker bound \(\exp[-a^2/(2(v+aB))]\) in Freedman's inequality
would not suffice here: its exponent is only of order
\(m/\sqrt{N\log N}\), which is too small by a factor \(\log N\).

\paragraph{Selecting an edge of \(W\).}
If \(i<T\) and \(X_i/g_i\ge m/2\), then
\eqref{eq:g-q} and~\eqref{eq:QY} imply
\begin{equation}\label{eq:ratio}
\frac{X_i}{Q_i}\ge \frac{m}{8M}.
\end{equation}
For \(0\le i\le I\), let \(S_i\) be the event that no pair of \(W\)
has been selected in the first \(i\) steps, \(T\ge i\), and
\(X_j/g_j\ge m/2\) for every \(j\le i\).
Then \(S_{i+1}\subseteq S_i\cap\{i<T\}\) for \(i<I\).
On \(S_i\cap\{i<T\}\), the probability that the pair selected at step
\(i+1\) belongs to \(W\) is \(X_i/Q_i\ge m/(8M)\),
by~\eqref{eq:ratio}.
Therefore
\[
\Prob(S_{i+1}\mid\Fil_i)
\le \left(1-\frac{m}{8M}\right)\ind_{S_i}.
\]
It follows that, for some absolute constant \(c_2>0\),
\begin{equation}\label{eq:S}
\Prob(S_I)\le \exp\left(-\frac{mI}{8M}\right)
\le \exp\left(-c_2m\sqrt{\frac{\log N}{N}}\right).
\end{equation}

\paragraph{Conclusion.}
There are at most \(N^k\) injective maps from \(V(H)\) to \([N]\).
For the edge set \(W\) of each of the resulting copies of \(H\), let
\(D_W\) denote the event in~\eqref{eq:deviation} and \(S_I(W)\) the
event \(S_I\).
If \(T=I\) and \(W\cap E(J_I)=\varnothing\), then either \(D_W\)
or \(S_I(W)\) occurs.
Consequently, writing \(\overline{J_I}\) for the complement of
\(J_I\),
\[
\{H\subseteq\overline{J_I}\}
\subseteq \{T<I\}\ \cup
\bigcup_{W}\bigl(D_W\cup S_I(W)\bigr).
\]
Choose \(A\) in~\eqref{eq:H} so large that
\(c_1A>4\) and \(c_2A>4\).
Since \(m\ge Ak\sqrt{N\log N}\), the bounds~\eqref{eq:T},
\eqref{eq:deviation} and~\eqref{eq:S} give
\[
\Prob(H\subseteq\overline{J_I})
\le o(1)+2N^k e^{-4k\log N}=o(1).
\]
Thus, for large \(N\), some outcome \(J=J_I\) of the process is a
triangle-free graph on \(N\) vertices whose complement contains no copy
of \(H\).
\end{proof}

\section{\texorpdfstring{\(K_3\)}{K3}-good graphs and Erd\H{o}s Problem 1182}\label{sec:good}

Every connected graph \(G\) on \(n\) vertices satisfies
\(R(K_3,G)\ge 2n-1\): on \(2n-2\) vertices, color the edges of
\(K_{n-1,n-1}\) red and the remaining edges blue.
The graph \(G\) is called \emph{\(K_3\)-good} if
\[
R(K_3,G)=2n-1.
\]
By a theorem of Chv\'atal~\cite{Chvatal77}, every tree is
\(K_3\)-good.
Define
\[
f(n)=\max\{e(G):v(G)=n,\ G\text{ connected and }K_3\text{-good}\},
\]
and let \(F(n)\) be the largest integer \(q\) with
\(0\le q\le\binom n2\) such that every connected \(n\)-vertex graph
with at most \(q\) edges is \(K_3\)-good.
The problem of determining the orders of magnitude of these functions
was raised by Erd\H{o}s~\cite[pp.~33--34]{Erdos78} and by Burr,
Erd\H{o}s, Faudree, Rousseau and Schelp~\cite{BEFRS80}; it is
Problem~1182 in~\cite{Bloom1182}.
Erd\H{o}s wrote that ``it seems certain that
\(f(n)/F(n)\to\infty\), \(F(n)/n\to\infty\).''
In~\cite{BEFRS80} our functions \(f\) and \(F\) are denoted \(g\)
and \(f\), respectively, and in~\cite{Brandt96} our \(F(n)\) is
denoted \(f(n;3)\).

For \(F\), Burr et al.~\cite[Theorem~1]{BEFRS80} proved
\[
\frac{17n+1}{15}\le F(n)\le\left(\frac{27}4+o(1)\right)n(\log n)^2,
\]
the lower bound for \(n\ge4\).
Brandt~\cite[pp.~7--8]{Brandt96} proved \(F(n)<84n\) for all
sufficiently large \(n\), and Nikiforov and
Rousseau~\cite[Section~5]{NR09} showed that almost all
\(100\)-regular graphs on \(n\) vertices are not \(K_3\)-good, so that
\(F(n)<50n\) for large \(n\).
Hence \(F(n)=\Theta(n)\), so \(F(n)/n\) does not tend to infinity,
while \(f(n)/F(n)\to\infty\) by the lower bound for \(f(n)\) below.

For \(f\), Burr et al.~\cite[Theorem~2]{BEFRS80} proved
\[
n^{3/2}\sqrt{\log n}\ll f(n)\ll n^{5/3}(\log n)^{2/3}.
\]
Sudakov's lower bound in~\eqref{eq:sudakov} improves the upper bound
to \(f(n)\ll n^{3/2}\log n\).
Theorem~\ref{thm:main} removes the remaining factor
\(\sqrt{\log n}\) and determines the order of magnitude of \(f(n)\).

\begin{corollary}\label{cor:good}
As \(n\to\infty\),
\[
f(n)=\Theta\bigl(n^{3/2}\sqrt{\log n}\bigr),
\qquad F(n)=\Theta(n).
\]
\end{corollary}

\begin{proof}
Let \(G\) be a connected \(n\)-vertex graph with
\(R(K_3,G)=2n-1\), and put \(m=e(G)\).
Since \(m\ge n-1\), Theorem~\ref{thm:main} applies for sufficiently
large \(n\). Thus
\[
c\,\frac{m^{2/3}}{(\log m)^{1/3}}\le2n-1<2n,
\]
which implies
\[
m\le\left(\frac2c\right)^{3/2}n^{3/2}\sqrt{\log m}
=O\bigl(n^{3/2}\sqrt{\log n}\bigr),
\]
using \(m\le\binom n2<n^2\).
This proves the upper bound for \(f(n)\).
The lower bound is~\cite[Theorem~2]{BEFRS80}.
The assertion for \(F(n)\) follows from
\cite[Theorem~1]{BEFRS80} and~\cite[pp.~7--8]{Brandt96}.
\end{proof}

The upper bound for \(f(n)\) does not require \(G\) to be connected:
by Theorem~\ref{thm:main}, every graph \(G\) on \(n\) vertices with
\(R(K_3,G)\le2n-1\) has \(O(n^{3/2}\sqrt{\log n})\) edges.
Hence the first assertion of Corollary~\ref{cor:good} also holds for
the function \(f(n)\) as defined in~\cite[p.~33]{Erdos78}, where the
maximum is over all graphs \(G\) on \(n\) vertices with
\(R(K_3,G)\le2n-1\).

\section*{Formalization}

A Lean~4 formalization, built on Mathlib, is available at
\url{https://doi.org/10.5281/zenodo.22697303}.
Its theorems
\begin{center}
\texttt{theorem\_one}\quad and\quad
\texttt{minimumRamsey\_asymptotic}
\end{center}
in the file \path{Erdos1182/MainTheorem.lean} derive the two
assertions of Theorem~\ref{thm:main} from a single hypothesis.
This hypothesis, \texttt{BennettBohmanEstimates}, states the
estimates (8) and (9) of~\cite{BB} for the triangle-free process, in
the form displayed in the proof of Lemma~\ref{lem:process}.
The rest of the proof of Lemma~\ref{lem:process} and the arguments of
Sections~\ref{sec:reduction} and~\ref{sec:proof} are formalized.
The formalization also proves the upper bound in
Theorem~\ref{thm:main}, by the construction of~\cite{Sudakov07} with
Shearer's bound~\cite{Shearer83} in place of~\cite{AKS80}; for
Shearer's bound it uses the formalization of Buys~\cite{Buys}.
The theorem \texttt{corollary\_six} derives
Corollary~\ref{cor:good} from the same hypothesis and the bounds
of~\cite{BEFRS80} and~\cite{Brandt96} quoted in
Section~\ref{sec:good}.

Subsequently, a Lean~4 proof of Corollary~\ref{cor:good} with no
hypotheses was made available in~\cite{Liesegang}.
According to its documentation, it follows the strategy of the first
version of this paper, which is part of the Zenodo record above, and
formalizes the required estimates for the triangle-free process
directly instead of quoting~\cite{BB}.

\section*{Use of generative AI}

GPT-6 Astra proposed the proofs of Theorem~\ref{thm:main} and
Proposition~\ref{prop:main}, drafted the manuscript, and generated the
Lean formalization.
The author checked the arguments, completed the final manuscript, and takes
full responsibility for the content.

\end{document}